\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.16in,top=1.13in,bottom=1.1in,headheight=22pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{booktabs,xcolor,fancyhdr,titlesec}
\usepackage{tikz}
\usepackage[unicode,bookmarksnumbered,breaklinks]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{HTML}{162D43}
\definecolor{accent}{HTML}{006960}
\definecolor{rulegray}{HTML}{B4C7C9}
\definecolor{quiet}{HTML}{485761}
\hypersetup{pdfauthor={Joshua Wicoff},pdftitle={A superlinear lower bound for the number of empty convex hexagons},pdfsubject={Open Inquiry preprint v1.0},colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .6ex minus .3ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex}{.6ex}
\newtheorem{theorem}{Theorem}

\newcommand{\heading}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\preprint}[2]{%
\thispagestyle{opening}\noindent{\sffamily\small\bfseries\color{accent}DISCRETE GEOMETRY}\par
\vspace{6pt}\noindent{\fontsize{21}{24}\selectfont\bfseries\color{ink}\raggedright #1\par}
\vspace{6pt}\noindent Joshua Wicoff\hspace{6pt}{\color{quiet}\small Independent Researcher}\hfill
{\small\sffamily\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}\par
\vspace{5pt}\noindent{\color{rulegray}\rule{\linewidth}{.6pt}}\par
\vspace{3pt}\noindent\textbf{Abstract.}\enspace #2\par
\vspace{5pt}}
\newcommand{\roles}{\section*{Contributions}
Joshua Wicoff directed the project and selected the result for publication.
OpenAI GPT models developed the mathematical argument, checked the proof internally and drafted the manuscript.
These checks do not constitute independent human verification or peer review.}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\exactpower}[1]{\pdfliteral direct{/Span << /ActualText (\pdfescapestring{\detokenize{#1}}) >> BDC}#1\pdfliteral direct{EMC}}
\begin{document}
\newcommand{\parthead}[2]{\clearpage\phantomsection\pdfbookmark[0]{Part #1. #2}{part#1}\noindent{\sffamily\small\bfseries\color{accent}PART #1}\par\smallskip\noindent{\LARGE\bfseries\color{ink}#2\par}\medskip}
\preprint{A superlinear lower bound for the number\\ of empty convex hexagons}{Let $X_6(n)$ be the minimum number of empty convex hexagons among all sets of $n$ points in the plane with no three collinear. We prove $X_6(n)/n\to\infty$. For every integer $t\ge4$ we give an explicit threshold $N_t$ beyond which $X_6(n)>(6t)^5 n$. The proof combines weighted counts of blocked chords, two angular orders and a bound on the number of points simultaneously northwest of two specified points under two convexity conditions. We use the published theorem that every 30 points in general position contain an empty convex hexagon.}

\section*{Introduction}
A six-element subset of a planar point set is an empty convex hexagon, or a \emph{6-hole}, if all six points are vertices of their convex hull and the hull contains no other point of the original set. We count each six-element subset once. Two holes may overlap.

Heule and Scheucher~\cite[Theorem 1]{hs} proved that 30 points suffice to force a 6-hole. See also the formal verification work of Subercaseaux et al.~\cite{formal}. We take the 30-point theorem as an input. Applying Valtr's counting implication~\cite[Theorem 2]{valtr} with $(k,s,t)=(6,31,1)$ then gives $X_6(n)\ge (n-60)/13$ for $n\ge60$. The question addressed here is whether the guaranteed number of holes per point grows without bound.

\begin{theorem}\label{main}
For every integer $t\ge4$ the integer $N_t$ specified in \S24 satisfies
\[
                X_6(n)>(6t)^5n \qquad(n\ge N_t).
\]
In particular, $\lim_{n\to\infty}X_6(n)/n=\infty$.
\end{theorem}

For example, to exceed $An$ for any prescribed real $A>0$, take $t=\max\{4,\lceil A^{1/5}/6\rceil\}$. The thresholds are extremely large. The inverse estimate in \S27 grows very slowly and does not imply a power saving of the form $X_6(n)\ge n^{1+\varepsilon}$ for fixed $\varepsilon>0$.

The corresponding problem for pentagons has a different history. Aichholzer et al.~\cite{five} proved a superlinear bound for 5-holes. Astudillo-Marb\'an and Sol\'e-Pi~\cite[\S1.1]{many} discuss the gap for six and use radial blocks in the study of five. We also draw on the visibility and weighted blocking argument of Nicolas~\cite[Theorem 12]{nic}. His quadratic estimate for hexagons assumes a bound on the ratio of interior points to vertices of a convex subset. We impose no such condition.

\clearpage
\section*{How the proof fits together}
The proof is by contradiction. If the number of holes is at most linear with a prescribed coefficient, a large angular block can be selected in which every hole is an upper cap in a suitable chart. Inside that block, a second selection controls the order of the entries in short intervals. The key geometric restriction is that the two cap conditions rule out a large common northwest set. The long windows used to count holes need the cap conditions only on the short tests inside them.

\medskip
\noindent\begin{tabular}{@{}p{.16\linewidth}p{.78\linewidth}@{}}
\toprule
\textbf{Sections} & \textbf{Role in the proof} \\
\midrule
1--3 & Count blocked chords and show when a pair of disjoint angular windows supplies an opposite pair of vertices of a hole.\\[5pt]
4--7 & Bound the exceptional views at one apex, using the union of all permitted bases and every vertex sharing a hole with the apex.\\[5pt]
8--12 & Impose the two cap conditions. A line cut reduces the common northwest set to two sets with additional geometric restrictions.\\[5pt]
13--16 & Control the order in which points can be inserted at a right pivot, including the boundary case with 22 intervening obstacles.\\[5pt]
17--19 & Use this order to obtain an absolute bound on the size of each of the two sets after the cut.\\[5pt]
20--23 & Turn the absolute bound into cuts on long windows. Weighted counts in upper and lower chains limit the number of bad centers.\\[5pt]
24--27 & Fix the constants, derive a contradiction for sets whose holes are all upper caps, extract such a set and invert the resulting threshold.\\
\bottomrule
\end{tabular}

\medskip
The two uses of angular selection have different scales. In \S26 the entire block must pass. In \S25 only short intervals at insertion prefixes must pass. In particular, the lengths of the final counting windows may exceed the fixed test width. All parameters of the final bound are chosen in \S24 before any of the sets used in those two selections.

\heading{Conventions for reading the estimates}
In each part, local letters refer to the set and the chart currently under consideration. A superscript in parentheses means iteration of a function, with the zeroth iterate the identity. An empty triangle or polygon is always tested relative to the specified point set. When passing to a subset cut out by a convex region, emptiness transfers back to the original set as explained in \S1.

\parthead{I}{Chords and opposite pairs}

The weighted blocking argument in \S2 uses ideas from Nicolas~\cite[Theorem 12]{nic}. We will count pairs of opposite vertices, so it is important to charge only one blocked side of each chord.

\section{Objects and conventions}

For a finite planar general-position set $P$, $H(P)$ counts unordered convex six-subsets whose closed convex hull meets $P$ in just those six points. Call them holes. $X_{6}(n)$ is the minimum for $|P|=n$. A subset cut out by a convex set is called an island. Its holes are holes of $P$ because the entire hull remains inside the cutting set. This applies to open and closed cuts. A segment-preserving projective change on a half-plane preserves hulls, convex position and emptiness there. We use only positive-denominator charts on their stated domains.

Write $s(a,b)$ for ordinary slope, using distinct horizontal coordinates. A positive triple is a counterclockwise ordered triple. An upper cap has every triple in increasing horizontal order negative, equivalently strictly decreasing consecutive slopes. A lower convex chain has all such triples positive. Reflection of the horizontal coordinate reverses the sorted order and the orientation sign together. An opposite pair is a pair of vertices three edges apart in a hole.

\section{Chords and disjoint convex groups}

Let $v$ vertices $B$ in convex position enclose $d$ other points of $P$. Work in the hull. For a chord $ab$ with at least two vertices on each side, call a point $z$ on a specified side visible if $abz$ is empty. Each triangle from $ab$ to a point on that side contains such a visible point, by minimizing area within the closed triangle off $ab$. A side with just one visible point is blocked. Its blocker lies in every triangle on that side and must be among the $d$ interior points.

Two visible points on one side give a convex quadrilateral with $a,b$. Neither lies in the other triangle and $a,b$ have strict supports. Retain either visible point $u$ and take a convex choice of a fourth point within this quadrilateral of minimum area. Any interior point would be outside $abu$, and $u$, being extreme, could not lie in the triangle formed by it with $a,b$. Thus that interior point would give a smaller convex choice. We have an empty quadrilateral retaining $u$. If neither side is blocked, join two such quadrilaterals along $ab$. Strict supports at $a,b$ ensure convexity there. This gives a hole with $a,b$ opposite. Only the existence of strict supports at the two endpoints for the combined figure is needed in this construction.

Give the chord weight $1/(\ell +2)$ for $\ell$ the smaller side count. Choose exactly one blocked side for every chord with any blocked side. Total weight charged to any one blocker is less than two. To see this, two chords charged to it must meet. For disjoint chords $ab,cd$ in cyclic order $a,b,c,d$ the blocker cannot be in either outer cap. In the cap opposite $c,d$ at $ab$ it would have to belong to $cda$ by the other obstruction, and conversely. In the middle it must be in $abc$ and $cda$, intersecting only on $ac$.

Orient each charged chord to put its selected side on the left. At each vertex at most one chord for a given blocker leaves and one enters. For two outgoing $ab,ac$ with $c$ left of $ab$ the blocker lies inside $abc$, to the right of $ac$. The reversed signs handle incoming chords. A chord having least $\ell$ for this blocker meets at most two others at its endpoints and at most $2\ell$ by crossing, using the $\ell$ vertices on the smaller side. Hence its entire class of charges weighs at most $(2\ell +3)/(\ell +2)<2$. The joint weight is at most $2d$.

There are $v(v-5)/2$ eligible unordered chords for $v \ge 6$ and at most $v$ with each denominator. If $t$ have a blocked side, set $u=\lfloor t/v\rfloor$ and $D=\lfloor v/2\rfloor +1$. The largest denominators can only reduce the weight. Therefore

\[
2d\ge v\sum_{i=D-u+1}^D 1/i\ \ge\ v\log\frac{D+1}{D+1-u}.
\]

Throughout, $\log$ without a base denotes the natural logarithm. We get $t < v[1+(v/2+2)(1-\exp (-2d/v))]$. Subtracting and allowing three opposite pairs per hole proves $6H(P \cap \operatorname{conv} B) \ge v^{2}\exp (-2d/v)-11v$, also trivial below six.

For $g$ nonempty groups in convex position with pairwise disjoint hulls, totaling $ym$ of $m$ points, the sum of their other enclosed counts is at most $m$. Cauchy--Schwarz on $v \exp (-d/v)$, then convexity of the exponential with weights proportional to $v$, gives the following for $H(P) \le Cm$.

\[
y^2\exp(-2/y)\le (6C+11)g/m.
\]

The zero case in this and later estimates uses the continuous value at zero.

\section{Two angular windows}

At a pivot $z$ take two angular lists, one in each open horizontal side $x<x(z)$ or $x>x(z)$, ordered separately by increasing slope from $z$. A window is a consecutive interval on one list. On that half-plane put

\[
T=s(z,u),\qquad Z=1/|x(u)-x(z)|.
\]

This chart has Jacobian $1/|x-x(z)|^{3}$. An open triangle from $z$ to two entries becomes the region between their $T$ coordinates and strictly above the segment joining them. Moving toward $z$ increases $Z$ on a fixed ray. All points in such a triangle lie on that same side. At a pivot, disjoint windows have disjoint hulls by their angular sectors and the two open half-planes.

Let $x(a)<x(q)$. Suppose disjoint windows $U$ at $q$ and $V$ at $a$ contain $a$ and $q$ respectively and each of these centers belongs as middle point to a positive triple in its window in list order. Then $a,q$ are opposite vertices of a hole.

Normalize by translation, shear and positive scaling to $a=(0,0)$, $q=(1,0)$. Write the triples $h,a,b$ and $p,q,d$. Here $h,d$ are above $aq$ and $b,p$ below. At $q$ choose $v$ with $T(a)<T(v)\le T(b)$ maximizing the transformed slope from $a$. At a choose $r$ with $T(q)<T(r)\le T(d)$ maximizing the transformed slope from $q$. The choices are in $U,V$ respectively. No other point is inside $aqv$ or $aqr$, since it would have larger transformed slope. The positive turns $h,a,v$ and $p,q,r$ persist by increasing the outgoing slope in each chart.

The lower quadrilateral $a,v,p,q$ is convex in that order. We have $x(v)<1$ and $x(p)>0$. At $v$ the determinant of $v,p$ is positive directly if $x(v)<0$. Otherwise $s(a,v)<s(a,p)$, since a reversed inequality places $v$ in $V$ between $p$ and $q$, and this gives the same sign. At $p$ the determinant of $v-q,p-q$ is positive directly if $x(p)>1$. Otherwise $s(q,p)>s(q,v)$, since the reverse places $p$ in $U$ between $a$ and $v$. The remaining turns follow from the lower side. Rotation by $\pi$ about the midpoint of $aq$ with the roles of the two pivots exchanged proves the upper quadrilateral $q,r,h,a$ convex as well.

The quadrilaterals meet in $aq$ and the turns at $a,q$ are positive. This gives the convex polygon $h,a,v,p,q,r$. Shrink the ear at $h$ by taking a point of the closed triangle $rha$ off $ra$ nearest to line $ra$. Shrink the ear at $p$ in $vpq$ in the same manner. These new ears are empty, their tips remain extreme across their respective bases, and the four retained vertices keep their supports. Together with the two empty central triangles they give the desired hole.

One extra conclusion holds if all holes are upper caps in $x$. One can choose the greatest-$x$ output vertex in $V$. Reflect vertically, use the construction and reflect back. This reverses slope order and orientation together. Renaming the vertices, the counterclockwise boundary now reads $h,a,v',p,q,r'$ with $h$ in $U$, $p$ in $V$, and $v'$ in the closed triangle $avp$ for some $v$ in $U$. Indeed $v'$ is the shrunk ear on the reflected lower side, adjacent to $a$ and the retained $p$. In increasing $x$ order $g_{1},\ldots ,g_{6}$ the boundary is clockwise. Write $a=g_{i}$ and $q=g_{i+3}$. If $i=1$ then $v'=g_{6}$ and $p=g_{5}$, impossible since $x(v)<x(q)$ and $v'$ is in $avp$. If $i=2$ then $g_{6}=p$, and if $i=3$ then $g_{6}=q$. Both are in $V$.

At any pivot, the centers failing to be middle points of positive triples in their own window are called bad. Every ordered triple of such entries in a window is negative. Thus they form an upper cap in $(T,Z)$ and are in convex position. Disjoint windows give disjoint convex groups of these centers. A count of successful unordered pairs is a count of distinct opposite pairs, hence at most three per available hole.

\parthead{II}{Exceptional views from an apex}

We make a single angular partition for all permitted bases at one apex. The hypothesis on vertices that share a hole with the apex is essential.

\section{Joint exceptional-view estimate}

Work in a set $S$ of $m$ points. For an apex $c$ in $S$ take any family of empty triangles $cab$. Let $B$ be the union of the base endpoints, and $D$ the set of all other points sharing any hole with $c$ in $S$. For each integer $i \ge 0$ let $Z_{i}$ be the set of points $z$ such that for some base $ab$ the segment $cz$ crosses $ab$ in both relative interiors and the open triangle $abz$ contains at most $i$ points of $S$. Let $Z_{-1}$ be empty.

Write $F(x)=2^{3x}$, using composition superscripts in parentheses. Let $q \ge \exactpower{2^{14}}$ and $t \ge 0$ be integers. Suppose

\[
|B|+|D|+2\le q^{10},\qquad m\ge F^{(t+1)}(q).
\]

Then $|Z_{t}|<m/q$ under either of the following assumptions.

\begin{enumerate}

\item $H(S)\le Cm$ with $1\le C\le q^{5}$.

\item Every $g$ nonempty convex groups with disjoint hulls totaling $ym$ points of $S$ satisfy $y \exp (-2(1-y)/y) \le 29g/m$. The special sets used below will have this property.

\end{enumerate}

Here and below a convex group means points in convex position. The proof works at equality in the two size assumptions.

\section{Why the new groups are convex}

At level $i$ cut the directions around $c$ at the rays to $B$, $D$ and $Z_{i-1}$ and at two opposite generic rays. Each open gap is contained in an open half-plane at $c$. The points of $Z_{i}$ in different open gaps have disjoint hulls.

Take three such points $u,z,v$ in clockwise angular order within a gap. Choose a base witnessing membership for $z$ alone. The entire gap lies in the shorter cone of this base since its endpoint rays are cuts. Order $a,b$ clockwise. By an orientation-preserving affine map take $c,a,b$ to $(0,0),(0,1),(1,1)$. On $y>0$ use the positive-orientation projective chart

\[
X=x/y,\qquad Y=1-1/y.
\]

The endpoints are $(0,0),(1,0)$. Every point of $S$ in the open cone is in $0<X,Y<1$, by emptiness of $cab$. Increasing $X$ is clockwise angular order. Work with the entire rectangle list and $a,b$ as ends, regardless of the witness used by any other entry. The downward direction tends to $c$.

Let $l$ maximize the chart slope $s(l,z)$ to the left of $z$, and $r$ minimize $s(z,r)$ to its right. Such choices are strict by general position. Unless $l=a$ it is strictly below $az$ and inside $abz$. Its own triangle with base $ab$ has at most $i-1$ interior points, by inclusion and loss of $l$ itself. The same argument holds on the right. Thus $l$ and $r$ are cuts, strictly beyond $u$ and $v$ on their respective sides.

If $u,z,v$ turn clockwise, choose $u'$ maximizing $s(u',z)$ strictly between $l,z$ and $v'$ minimizing $s(z,v')$ strictly between $z,r$. Comparing with $u,v$ and averaging subsegment slopes on the outside gives

\[
s(l,u')>s(u',z)>s(z,v')>s(v',r).
\]

Every other entry between $l$ and $z$ lies above the extended line $u'z$. On the side left of $u'$ the segment $lu'$ is below that extension. The same reasoning on the right excludes points below the entire four-edge chain. Its closed lower region between the two outer verticals is convex, with all heights below one. The inverse image, adding $c$, is the union of the four closed triangles from $c$ to its successive edges. It is convex by preservation of segments and closure. Its five finite corners and the apex $c$ are extreme. The full list and the empty triangle $cab$ exclude all blockers. This gives a hole through $c$ and $z$, impossible since $z$ is off the $D$ cuts.

Hence every triple turns counterclockwise in the stated order and each gap group is convex. In particular no common base for the three entries is assumed. Dropping the cuts for the other bases or using only qualifying entries in the slope choices would lose this implication.

\section{Finite arithmetic}

Let $P=|B|+|D|+2$ and set $z_{i}=(|Z_{i}|+P)/m$, including $i=-1$. Write $y_{i}$ for the fraction of $m$ retained in the open gaps at level $i$. The number of gaps is at most $mz_{i-1}$. Omitting the cut positions costs at most $|Z_{i-1}|+|B|+|D|$. By Part I or the second hypothesis respectively,

\[
\begin{aligned}
 z_i&\le z_{i-1}+P/m+y_i,\\
 y_i^2e^{-2/y_i}&\le(6C+11)z_{i-1}
 \quad\text{or}\quad
 y_i e^{-2(1-y_i)/y_i}\le29z_{i-1}.
\end{aligned}
\]

Use $x=F^{(t-i)}(q)$ at step $i$. At the first step $z_{-1}\le x^{10}/F(x)$. At subsequent steps the induction gives $z_{i-1}<1/F(x)$. Always $P/m\le x^{10}/F(x)$. For $x \ge \exactpower{2^{14}}$ one has

\[
\begin{aligned}
 (6x^5+11)(x+1)^2 e^{2(x+1)}x^{10}&<2^{3x},\\
 29(x+1)e^{2x}x^{10}&<2^{3x},\\
 2x^{10}x(x+1)&<2^{3x}.
\end{aligned}
\]

Indeed $\log 2 > 2(1/3+1/81)>20/29$ from the positive series for $\log ((1+t)/(1-t))$ at $t=1/3$. Thus $\log _{2} e<29/20$. After reserving $2.9x$ in the base-two logarithm of the bounds, the remaining terms are at most $10+17 \log _{2} x < x/10$, first at $\exactpower{2^{14}}$ and then by derivatives. Both functions of $y$ on the left in the group inequalities strictly increase. Testing at $1/(x+1)$ yields $y_{i}<1/(x+1)$. The two other terms together are less than $1/(x(x+1))$. Therefore $z_{i}<1/x$. This proves the estimate.

\section{Using the estimate}

A non-cap hole in a pivot chart of Part I has a positive triple consecutive in its own angular order. Otherwise its successive slopes decrease. The middle apex $c$ lies below the segment of the other two and the pivot is at upward infinity, so the crossing test holds for their base. The triangle of these three vertices is empty. The other vertices of the hole are outside the open angular range of the base. In a $w$-point interval containing all obstacles there are consequently at most $w-6$ of them. Consecutiveness here is among the six vertices.

A full angular block at a pivot is an island. So is any consecutive subsector at any stage of insertion by increasing horizontal distance from the pivot, by also cutting with a vertical strip. Every obstacle to a test in such a subsector has direction between the base directions and horizontal distance no greater than the farther endpoint's. Thus all obstacles are present even at the insertion stage. Whenever a test implicates an apex $c$ at a pivot, their pair identifies just one full block. Charging the pair once accounts for all possible prefixes, intervals and bases with that apex in that block.

For use on either side, reflect the horizontal coordinate if necessary so that the pivot $q$ is to the left. Such reflection reverses slope order and orientation together, preserving the angular cap test. Use

\[
X=-1/(x-x(q)),\qquad Y=(y-y(q))/(x-x(q)).
\]

The chart preserves orientation on $x>x(q)$ and keeps this horizontal order. Increasing $X$ is increasing horizontal distance from $q$. The angular chart of Part I is $(Y,-X)$. The disjoint-interval arguments apply equally before and after reversal of the list.

\parthead{III}{Two cap conditions}

In Parts III--V we will show that, under the two cap conditions below, any two prescribed points have fewer than $b=2F^{(22)}(\exactpower{2^{37}})$ common northwest points, where $F(x)=2^{3x}$. This part treats the geometry without assuming a bound on the number of holes.

\section{The two orders and the shadows}

Take $V$ in general position with $x$ and $y$ individually distinct. Every hole is assumed an upper cap in $(x,y)$ and $(y,-x)$. Southeast means strictly greater $x$ and strictly smaller $y$. The southeast set of $v$ in $V$ is $Q(v)$. Clockwise boundary order is increasing $x$ up to cyclic rotation, and likewise increasing $y$. Just one edge decreases in $y$ around that boundary. Since slopes in increasing $x$ decrease, the first five $y$ values increase and the sixth either increases or falls below the first. In particular no vertex has two other vertices of the same hole southeast of it.

Let $B$ be an increasing empty five-point upper cap, where increasing means in both coordinates. In the open $x$ span of $B$ no other point of $V$ lies below its chain. A point between the chain and its endpoint chord would be inside. From a point below the chord take a minimum-area triangle off the chord in the resulting closed triangle. Its new tip still has intermediate $x$. Vertical endpoint supports make the union with the pentagon convex and empty, contradicting the $x$-cap condition. The same argument in $(y,-x)$ excludes points to the right of the chain between its $y$ extremes.

A point southeast of one member must therefore be to the right of the last and below the first. This gives the identical set $Q$ at every member of $B$. Every point of $V$ in $\operatorname{conv}(B \cup Q)$ other than $B$ belongs to $Q$. Indeed the hull lies on the interior sides of all increasing chain edges, whose slopes are positive, and no farther left or higher than the extremes of $B$. Within the $x$ span it is below the chain and within the $y$ span to its right, giving precisely the two exclusions. Each member of $B$ remains extreme. The same assertions hold for an increasing six-hole by the five-subsets, whose southeast sets agree by overlap and whose spans cover the whole chain.

\section{A forced point}

Suppose $Q$ is nonempty. For any four members of $B$ with outer members $a,b$ and inner members $c,d$ in increasing order, the quadrilateral $acdb$ is empty. The side across $ab$ from $c,d$, restricted to the interior sides of $ac$ and $db$, contains $Q$. For each $h$ in $Q$ a minimum-area choice off $ab$ in the closed triangle $abh$ gives a visible $z$ from $Q$. The hull exclusion and extremality of $B$ justify this last membership.

Only one such visible point in $Q$ is possible. Two distinct ones would give an empty quadrilateral on $ab$ on their side as in Part I. The support lines $ac,db$ expose $a,b$ and apply to the shrunken choice too. The new off-base points remain in $Q$ by the hull exclusion. Joining to $acdb$ gives a hole with two points southeast of an original vertex, impossible. This argument also works for another empty quadrilateral when all proposed viewers are in that exterior region, all new points are in $Q$, and one retained vertex is northwest of all of $Q$.

The unique visible $w$ must be the least-$x$ member of $Q$, since it is in the triangle for every $h$ and both base endpoints are left of $Q$. For every $h$ in $Q$ other than $w$, it is strictly inside $abh$ and northwest of $h$. Thus $Q$ is the union of $\{w\}$ and $Q(w)$, and $w$ determines the class of all points with this $Q$. The same $w$ works for every choice of four. In particular the endpoint triangle attaching $w$ to $B$ is empty. The increasing supports retain all five old vertices, giving a hole.

For clarity, on $x<x(h)$ use the positive-orientation chart

\[
\tau=\frac{y-y(h)}{x(h)-x},\qquad Z=-1/(x(h)-x).
\]

The point $h$ is at downward infinity. The triangle of $h$ with a base becomes the region below the segment between the two $\tau$ values. The increasing vertices keep their order in $\tau$ when $h$ is southeast of them. The first and last four in $B$ show that for every $h$ in $Q$ other than $w$, the angular position of $w$ is strictly between the second and fourth vertices.

\section{Excluding increasing six-holes after one line cut}

An increasing six-hole $f_{1},\ldots ,f_{6}$ cannot have $|Q|\ge 3$. Otherwise all five-subsets give the same $w$. Its attachment across $f_{1}f_{6}$ gives an empty convex seven-vertex polygon by the visibility and supports just proved. For any $h$ in $Q$ other than $w$, the first and last four put $w$ strictly between $f_{3}$ and $f_{4}$ in the downward chart at $h$. It is below $f_{1}f_{6}$. Consequently $f_{1},f_{2},f_{3},w$ and $w,f_{4},f_{5},f_{6}$ are empty upper quadrilaterals in that chart. The two turns next to $w$ follow because the lines of the adjacent increasing chain edges lie above the endpoint chord there.

For the bases $f_{1}w$ and $wf_{6}$ separately apply the forced-point argument of \S9 with viewers $h$ in $Q$ other than $w$. The downward chart shows that each $h$ lies across the base and on the interior sides of the two neighboring supports. These are supports through the same actual vertices for every $h$. All off-base choices lie in $Q$ minus $w$ by the original hull exclusion and extremality. Two choices for either base would again give a hole with an original vertex northwest of two others. Each forced point must be the least-$x$ member of $Q$ minus $w$, since $w$ precedes every $h$ in $x$. Thus the two points agree. Choose $h$ in $Q$ distinct from $w$ and this common point. The open triangles $f_{1}wh$ and $wf_{6}h$ are disjoint since $w$ is inside $f_{1}f_{6}h$. A point strictly in both is impossible.

Now take any two prescribed points $h,h'$ of $V$. The common strict northwest region is an island. For an increasing hole there $Q$ must consist of just $h,h'$. One is $w$, and from the other it lies angularly between $f_{3}$ and $f_{4}$. Hence that hole straddles the fixed line $hh'$. Split the region into its two open sides. There are no points of the region on the line. Within each side $A$ all holes have the remaining form

\[
x(f_1)<\cdots<x(f_5)<x(w),\qquad y(w)<y(f_1)<\cdots<y(f_5).
\]

Call this form special. Its last vertex is indeed the forced $w$ of its first five because their endpoint triangle to it is empty. All $Q$ sets used in identifying the classes remain those of the original $V$.

\section{Convex groups in the chosen region}

Within every class that supplies a core $f_{1},\ldots ,f_{5}$, choose one of $h,h'$ different from $w$. Color by the sides of the line from that chosen viewer to $w$. Every core in the class straddles the line with the angular position of $w$ strictly between $f_{2}$ and $f_{4}$. Hence the opposite pairs $f_{1}f_{4}$ and $f_{2}f_{5}$ have opposite colors in the same class. Once $f_{3}$ is fixed, the only remaining pair $f_{3}w$ is fixed. Unused classes need no coloring.

In an island of $A$ take $v$ vertices in convex position enclosing $d$ others. Give each eligible chord of shorter cyclic step $j$ weight $1/(j+1)$. As in Part I at most $2d$ total weight has a blocked side. Every other eligible chord is an opposite pair. The $f_{3}w$ pairs have weight at most $v/4$ in all. For the other pairs restrict the polygon order to the $a$ vertices in one class. Their two colors are cyclic intervals since a line separates them. At shorter cyclic step $i$ at most $2i$ unordered pairs cross colors, by marking the at most two color changes on the oriented arcs of length $i$. Reinsertion of other vertices cannot decrease the shorter cyclic step. This class contributes at most $\sum 2i/(i+1) \le a$ over $i=1,\ldots ,\lfloor a/2\rfloor$, and the sum over classes is at most $v$.

The total eligible weight is at least $v \log (v/8)$. For $v \ge 8$ use the $v$ chords at each cyclic step from $3$ to $\lfloor (v-1)/2\rfloor$, ignoring diameters, and integrate $1/x$ starting at $4$. For smaller $v$ the lower bound is nonpositive. Thus $v \log (v/8)\le 2d+5v/4$. Summing over $g$ disjoint nonempty convex groups totaling $ym$ points out of $m$ and using convexity of $v \log v$ gives

\[
y\exp(-2(1-y)/y)\le 8e^{5/4}g/m<29g/m.
\]

The total other enclosed count is at most $m-ym$. The numerical comparison follows from $\log _{2} e<29/20$ and $29/8>2^{11/6}>2^{29/16}$, using $(9/5)^{6}>32$ and $29/16>9/5$.

\section{Flags and exceptional views}

In this $A$, for a cutoff $D$ flag each $w$ of a class supplying a hole whose class size in $A$ exceeds $D$. There are fewer than $m/D$ flags. Holes with unflagged last point number at most $mD^{4}$ by summing fifth powers of the small class sizes.

Consider full left blocks at pivots $q$ to their right in $A$. Omit blocks touching a flag. In any tested hole in a surviving block all core points are from a small class. For any of them $c$, the other vertices on holes through $c$ as a core member are in its class or its fixed $w$. Holes through $c$ as last vertex use a single class, small because $c$ is unflagged. Thus there are at most $2D+1$ other vertices sharing a hole with $c$. Base endpoints from these holes obey the same bound. The actual crossing apex can never be last when $q$ is farther right than the hole, since both base points would be strictly to its left.

Use Part II with input $R \ge \exactpower{2^{14}}$ and $2(2D+1)+2 \le R^{10}$. For blocks of length $L$ and obstacle allowance $t$, assuming $m\ge F^{(t+1)}(R)$, discard a full block whenever it contains the actual apex of a qualifying crossing through a base of a hole of the indicated kind, with $q$ to its right. Remainders, flagged blocks and exceptional discards together cost less than the following fraction of $m^{2}$ directed entries, allowing slack for remainders.

\[
2L/m+L/D+L/R.
\]

This calculation uses only one union of permitted bases at each apex. The much larger bound $mD^{4}$ on possible output holes is reserved for the final contradiction.

\parthead{IV}{Rigidity at a right pivot}

In each retained left block, 12 obstacles suffice for entries above the pivot and 21 suffice for the sparsity argument below it. We treat the case of equality at 22 obstacles explicitly.

\section{Coordinates and the easy side}

Use $A$ of Part III. At a pivot $q$ to the right of the entries in a kept block use

\[
X=-1/(x(q)-x),\qquad Y=(y-y(q))/(x(q)-x).
\]

This is Part II after horizontal reflection. In $(X,Y)$ all holes in islands on this side are upper caps. The angular chart is $(Y,-X)$. Time is insertion index by increasing $X$, hence later means smaller original $x$. Position refers to increasing $Y$. Both orders are strict. No $Y$ is zero.

In a block kept with allowance at least $12$, at most $29$ entries have $Y$ positive. Otherwise take $30$ consecutive such entries, an island. Its hole has five increasing original core points $f_{1},\ldots ,f_{5}$. Their $Y$ increase since the numerators are increasing and positive and denominators decreasing and positive. In the angular chart these five turn positively in that order by the reflection. Thus $f_{2},f_{4}$ give crossings through $f_{1}f_{3}$ and $f_{3}f_{5}$ toward $q$. The $q$-side triangles have disjoint interiors, exclude the five points and stay in the angular interval. One has at most $\lfloor 25/2\rfloor =12$ obstacles. Its unflagged core apex would have caused a discard.

\section{An implication of the two local orders}

Restrict to the consecutive part with $Y$ negative. If every hole of an island $U$ there is also an angular cap, every such hole increases in both $X,Y$. Indeed in increasing $X$ order $v_{1},\ldots ,v_{6}$, the original order is reversed. Set $t_{i}=y(v_{i})-y(q)$ and $d_{i}=x(q)-x(v_{i})$. Then

\[
0<d_1<\cdots<d_6,\qquad t_1<t_6<t_5<t_4<t_3<t_2<0.
\]

Thus $Y_{1}=t_{1}/d_{1}<Y_{6}=t_{6}/d_{6}$. Part III applied to the two local cap conditions excludes any final drop and proves increase.

In such a $U$ there cannot be a hole all of whose points are locally northwest of some $k$ in $U$. Its first five in increasing $X$ give an empty increasing cap. In the triangle of its endpoint chord with $k$, choose a minimum-area triangle off the chord. The rising cap edges support the whole triangle on their interior sides, exposing all five old vertices. Attaching the empty triangle gives a hole. If the added point has intermediate $X$ it is below the chord, contradicting the cap condition. Otherwise it has $X$ greater than the fifth and smaller $Y$ than the fifth, contradicting increase. Here the point selected by area may differ from $k$.

\section{The rigid interval}

From now on use blocks kept at allowance $21$. Consider any consecutive interval of $28$ in $Y$ at any $X$ prefix. Suppose it has a hole $H$ failing the angular cap condition. Write its original order as $f_{1},\ldots ,f_{5},w$. The least $Y$ of the hole is at $w$ since its numerator is most negative and its denominator smallest. Its order $w,f_{5},\ldots ,f_{1}$ in increasing $X$ is an upper cap. Thus $Y$ first increases up to one maximum and then decreases, allowing no decreasing part when the maximum is last. A maximum at $f_{1}$ would give the angular cap too. Hence $Y(f_{1})<Y(f_{2})$.

In the chart $(Y,-X)$ the point $f_{1}$ has least height in $H$. It is interior in angular order, so its triple with the adjacent angular vertices of $H$ is positive. The $q$-side test must contain all $22$ other points of the interval in its open triangle. Indeed at most $22$ are available by Part II and the block survived a cutoff of $21$. They all occur between the two neighbors in angular position. In particular $w$ starts the interval.

Each obstacle has original $x$ greater than $x(f_{2})$ because the other two endpoints of the test are at least that far right. It has $y$ greater than $y(w)$ by the triangle. An obstacle below $f_{2}$ in $y$ would be southeast of $f_{2}$ but higher than $w$, contrary to \S9. Thus $w$ has the least original $y$ of all $28$. The two latest insertions are $f_{1}$ then $f_{2}$ when ranked from latest to earliest. The latter follows $f_{1}$ in angular order and has least original $y$ among all entries after $f_{1}$.

Now take any $k$ with at least $28$ earlier entries following it at insertion. Use $k$ and its first $28$ successors and include $q$. The closed sector and the strip $x(k)\le x\le x(q)$ cut out an island of exactly $30$. The point $k$ has smallest $x$ and $y$. For every successor $v$ the inequalities $Y(k)<Y(v)<0$ and $d(k)>d(v)>0$ give $y(k)<y(v)$, writing $d(v)=x(q)-x(v)$. The point $q$ has greatest $x$ and $y$. Neither can occur in a special hole. The 30-point theorem gives a hole among the $28$. If all holes of the $29$ entries excluding $q$ were angular caps, this supplied hole and $k$ would contradict \S14. Thus a failing hole occurs among the $28$. We have proved in particular that at every such insertion the immediate successor has least original $y$ among the next $28$.

Return to any failing interval of $28$ above and assume that $f_{1}$ itself had at least $28$ earlier successors at its insertion. All entries after $f_{1}$ within the interval were already present. Its successor $f_{2}$ at distance at most $27$ must be immediate. Otherwise the entry immediately after $f_{1}$ has $y$ greater than that of $f_{2}$, violating the least-$y$ conclusion. Thus the $22$ obstacles are all before $f_{1}$.

If the angular maximum is beyond $f_{2}$ along the arc $w,f_{1},f_{2},\ldots$ of the boundary, then $f_{2}$ lies on the lower boundary in the angular chart and is positive with its two angular neighbors. Indeed that arc is counterclockwise and increases in angular coordinate up to the maximum, hence is the lower chain. Its test starts at $f_{1}$, so none of the $22$ obstacles can be in it. This is impossible. The maximum is $f_{2}$. The only order is therefore

\[
w,\ f_5,\ f_4,\ f_3,\ \text{22 intervening entries},\ f_1,\ f_2.
\]

Before proving adjacency it would be unsafe to assume that two positive triples have disjoint test interiors.

\section{Moving from one pair to the next}

At the insertion of $k$ suppose a previously inserted $v$ has at most four entries between it and $k$, all inserted earlier than $v$. Suppose at least $64$ entries inserted before $v$ are strictly after both in $Y$. Then positions $27$ and $28$ after $k$ form an adjacent pair $f_{1},f_{2}$ strictly after both input entries. Their times are strictly between those of $v$ and $k$, with $f_{1}$ the later member.

To prove this take the next $28$ after $k$. Whenever their latest insertion $f_{1}$ has time at least that of $v$, it had at least $64-28$ earlier successors and the exact order in \S15 applies. If $v$ is after $k$ it is in the first five positions, so both $f_{1}$ and $f_{2}$ are later in time. If $v$ is before $k$ the conclusion likewise holds whenever any of the first $26$ after $k$ is later in time than $v$. It remains to exclude $v$ before $k$ with all those $26$ earlier than $v$.

In that case take the interval of $29$ starting at $v$ and include $q$. There is a hole. The point $v$ could be only $w$, being first in angular order. At most two points have smaller original $x$ than $v$, namely $k$ and possibly its 27th successor. Hence $v$ cannot occur.

If $v,k$ are adjacent, $k$ cannot occur either. It has least $x$ and is first in $Y$ among the remaining $28$. Thus all holes use the $27$ after $k$, and any angular failure has at most $21$ obstacles since the other entries are outside its angular range. Apply \S14 in the island consisting of $k$ and these $27$, using the supplied hole and $k$.

If one to four entries intervene then every entry other than $v,k$ is earlier than $v$. A hole using $k$ cannot be an angular cap by \S14 applied to that hole, since $k$ would be last in $Y$ but at most four available points precede it. If every hole were an angular cap, $v$ would be locally southeast of all their vertices and \S14 in the island of $29$ gives a contradiction. Thus there is a failing hole among the $28$ after $v$. Its $f_{1}$ must be $k$ as the latest insertion. The exact order applies since $k$ has at least $64$ earlier successors. But $k$ is in position two through five in this interval, contradicting position $27$. This proves the pair assertion.

\parthead{V}{A bound on common northwest points}

Under the two cap assumptions of Part III, the number of points strictly northwest of both of any two distinct points of $V$ is less than
\[
 b=2F^{(22)}(\exactpower{2^{37}}),\qquad F(x)=2^{3x}.
\]

\section{Sparsity at a time cutoff}

In a retained negative list with allowance $21$ as in Part IV, at any insertion stage call entries present at a specified earlier cutoff old and the others new. Any interval with at most four old entries and at least $512$ old strictly after it contains at most one new entry.

Otherwise choose two consecutive new entries in such an interval. At the insertion of the later member they have at most four intervening entries, all earlier than the earlier member, and at least $512$ entries beyond both inserted before that earlier member. Minimize the difference of insertion times over all pairs satisfying these last conditions at insertion of their later member. Put $t$ one less than the earlier time of the minimizing pair, so an entry is old at this cutoff if it was inserted by time $t$.

Use the move in \S16 from a pair to the adjacent pair in positions $27$ and $28$ after the later member. It ends strictly farther right in $Y$, with both times strictly between the preceding times. The output is adjacent also at the insertion of its later member. Every entry inserted by time $t$ is present at all such insertions. Each move passes at most $28$ entries that were already present at time $t$. The later member of the resulting pair is on the left.

Make two moves, obtaining first $P$ and then $Q$. Beyond $Q$ there remain at least $512-56=456$ entries that were present at time $t$. At the insertion of the left member of $P$ the $28$ successors have the exact order of \S15. The right member of $P$ is $w$ and $Q$ is $f_{1},f_{2}$. In time order

\[
t<\operatorname{time}(w)<\operatorname{time}(f_5)<\operatorname{time}(f_4)<\operatorname{time}(f_3)<\operatorname{time}(f_2)<\operatorname{time}(f_1).
\]

Start a separate sequence of $18$ moves at $w,f_{5}$, adjacent at the insertion of $f_{5}$. Every resulting time is strictly between those of $w$ and $f_{5}$. Count the two output entries of the first move. Each further move starts with an adjacent pair later on the left, so its right member is the $w$ of its own forced list. Its five associated core vertices are strictly after that member and have times between the input times. Count all five. All were inserted after $t$, are distinct from earlier counts by their positions, and are no farther than the right end just reached. Each such move passes at most $22$ entries present at time $t$, since the $28$ include this $w$ and five core vertices. Even before the last move, the number of entries still to the right that were present at time $t$ is at least $512-56-28-16\cdot 22=76>64$. Thus \S16 applies at every move.

The $2+17\cdot 5=87$ counted entries were present at the insertion of the left member of $P$. At most $28$ of them lie in the interval from the initial $w$ through the right end of $Q$. Thus at least $59$ are strictly beyond $Q$. They are distinct from the entries present at time $t$ and were inserted before the earlier member of $Q$. At insertion of its later member, $Q$ therefore has at least $512-56+59=515$ entries beyond it older than its earlier member. The time difference is strictly smaller, a contradiction. The separate sequence, and its earlier times, are what allow the cutoff to be changed without losing the suffix.

\section{Two coordinate systems on the same side of the cut}

Suppose one side $A$ of the line cut of \S10 has $m \ge F^{(22)}(\exactpower{2^{37}})$ points. In addition to $x,y$ use $x'=-y$, $y'=-x$. This transformation preserves the southeast relation and exchanges the cap conditions up to horizontal reflection. It changes $f_{1},\ldots ,f_{5},w$ into $f_{5},\ldots ,f_{1},w$. The same classes and last vertices apply.

First, only to compare ranks in the two original coordinates, use \S12 and the positive-$Y$ part of \S13 with $12$ obstacles and

\[
L_+=\exactpower{2^{110}},\quad D_+=R_+=\exactpower{2^{200}}.
\]

The reserve $2(2D_{+}+1)+2$ fits $R_{+}^{10}$, and $m\ge F^{(13)}(R_{+})$ since $R_{+}<F(\exactpower{2^{37}})$. The number $I$ of pairs $x(a)<x(q)$, $y(a)>y(q)$ is bounded by counting the positive-$Y$ list entries at $q$, giving

\[
I/m^2<2L_+/m+L_+/D_++L_+/R_++29/L_+<2^{-88}.
\]

Take low and high halves in each of $x$ and $y$, with low size $\lfloor m/2\rfloor$. If $h$ points are $x$-low and $y$-high then $h$ are $x$-high and $y$-low. All $h^{2}$ pairs between the two disagreements are inversions. Hence $h<2^{-44}m$. No deletions from this auxiliary count are retained.

\section{Keeping separated windows}

Start again in $A$. In each order use \S12 with $21$ obstacles and $L=\exactpower{2^{31}}$, $D=\exactpower{2^{50}}$, $R=\exactpower{2^{37}}$. The reserve fits $R^{10}$ and the size threshold holds. Flags at this $D$ are the same in both orders. Keep the negative parts only. The loss per order, including positive entries by \S13, is less than $\delta m^{2}$ where

\[
2L/m+L/D+L/R+29/L<\delta=1/64+1/65536.
\]

Consider pairs $a,q$ with $a$ low in both coordinates and $q$ high in both. Their count exceeds $(1/2-2^{-44}-1/m)^{2}m^{2}$. At each such $q$ use the original left lists, declaring the $x$-high entries old. At each such $a$ use the left lists in the primed order, declaring the original $y$-low entries old. These are time cutoffs since insertion is from the right in the corresponding horizontal coordinate.

Within each kept negative part with $O$ old entries remove the prefix through the $(O-512)$-th old when $O>512$, empty otherwise. This loses at most $O/5+1$ new entries. Indeed divide the prefix at each fifth old, ignoring each such end old when applying \S17, and include the possible final partial group. In the suffix split at and omit all old entries, at most $512$. The remaining windows number at most $513$ per block. In the original windows split also at and omit all $x$-low $y$-high entries. They were not eligible centers.

The sum of $O$ over both systems is at most $m^{2}/4$. The original order charges within-high $x$ pairs at their rightmost endpoint, and the other charges within-low $y$ pairs at the endpoint of smaller $y$. The two within-half binomial counts sum to at most $m^{2}/4$. With the number of blocks this gives at most $m^{2}/20+2m^{2}/L$ lost pairs from the prefixes.

An original window at $q$ now has only points low in both orders. The primed window at $a$ has only original $y$-high entries. Thus they are disjoint. The latter is an original right window. Indeed all its members are above and right of $a$. On this part the primed slope is the reciprocal of the positive original one, reversing the order and orientation sign together, and the entire above-right part is consecutive in either list. The middle-positive-triple condition is preserved.

Each pivot uses at most one system. Its number of windows is at most $513m/L+h <514m/\exactpower{2^{31}}$. The bad centers of Part I give disjoint convex groups. By \S11 their total fraction is less than $1/6$ since

\[
29\cdot514/\exactpower{2^{31}}<1/(6\cdot23000)<\exp(-10)/6.
\]

Indeed the exponential series for $e$ through degree five plus $7/(6\cdot 720)$ is less than $2.72$, and $e^{10} < \exactpower{7.4^{5}} <23000$.

Use the reflected endpoint choice of \S3. The distinct opposite pairs obtained exceed the following fraction of $m^{2}$.

\[
\left(\tfrac12-2^{-44}-1/m\right)^2-2\delta-1/20-2/L-1/6>1/1024.
\]

Each output's greatest original $x$ occurs at an unflagged point of the right window at $a$. Thus \S12 allows at most $3mD^{4}$ such opposite pairs. Since $m\ge F(R)>3072D^{4}$, this is a contradiction. Both sides of the line cut have fewer than $F^{(22)}(\exactpower{2^{37}})$ points. This proves the rectangle theorem.

\parthead{VI}{Insertion and weighted gap counts}

We use $b$ from Part V to choose a fixed width $W$ for a test. The lengths of the windows in the counting argument can grow with the prescribed density.

\section{A second insertion rule}

Set

\[
\begin{aligned}
 p&=\lceil\sqrt{2b}\rceil,\quad e=\lceil b/p\rceil,\quad f=\lceil (b+e)/p\rceil,\\
 W&=b+p+1+e+f,\qquad r=b\big(2+\lceil b/(f+2)\rceil\big).
\end{aligned}
\]

Here $e$ is a local integer. Insert by increasing $X$ into the order of $Y$, with distinct coordinates. At any stage and any earlier cutoff use old for the entries already present at the cutoff and new for the rest. Assume that no interval of at most $W$ positions at any stage and cutoff contains two new followed by $b$ old as a subsequence. Then an interval with fewer than $p$ old and at least $r$ old strictly after it contains at most one new.

Call an interval with fewer than $p$ old and at least two new a trigger. From a trigger with $b$ old beyond it continue just after the interval through the $b$-th following old. This continuation contains at least $e+f+1$ new entries. Otherwise from the second-last new in the trigger we have at most $2+(p-1)+b+e+f=W$ positions, including a forbidden subsequence.

Divide the continuation into $e$ parts ending at each $p$-th old and the last old. Ignore the end old of each part. The rightmost part with at least two new entries exists. Use it through its last new as the next trigger. Reaching its end passes at most $b$ old and at least $(e+f+1)-(e-1)=f+2$ new positions beyond the original trigger.

Suppose the claim fails with least difference between stage $s$ and cutoff $t$. Fix the bounds of the violating trigger and its continuation $J$ in the underlying $Y$ order. Use $t$ as cutoff. At any intermediate stage, if $J$ contains a trigger then there are already $b$ new entries strictly beyond $J$. Indeed take such a trigger ending at the rightmost possible new position in $J$. The first advance must end beyond $J$, even if its trigger straddles that end. The next $\lceil b/(f+2)\rceil$ advances pass at least $b$ new entries wholly beyond $J$. At least $r-b$ old entries lie strictly beyond $J$ throughout, enough for all advances even at equality.

At $s$ a trigger exists in $J$ by its partition into $e$ parts. Let $v$ be the first time after $t$ when $b$ new entries are strictly beyond $J$. At $v-1$ there was no trigger in $J$. At $v$ the insertion is outside $J$, so at most $e$ new entries are in $J$. Change cutoff to $v$. At least $r$ entries beyond $J$ are now old, and at most $b+e$ within it, including its last entry. Divide $J$ into at most $f$ parts by these old entries as before. At $s$ each part after ignoring its end old has at most one $v$-new entry by minimality of the time difference, trivially so if $v=s$. This gives at most $e+f$ entries new relative to $t$ in $J$, contradicting the lower bound. All changes of cutoff here use the entries between fixed bounds at that time.

\section{The window cuts}

Let $S$ be an $m$-point set all of whose holes are upper caps in original horizontal order. At each pivot use both angular lists in full blocks of size $L$ and use the coordinates of \S7, after horizontal reflection on the left. Suppose a retained block has the angular cap condition in every consecutive $Y$ interval of length at most $W$ at every prefix in $X$. The other cap condition in $(X,Y)$ is inherited on these islands. Two new followed by $b$ old in such an interval would have $b$ points strictly northwest of both new points. This contradicts Part V, so \S20 applies.

Divide $S$ into $32$ bands by horizontal rank with sizes differing by at most one. On each side of a pivot order the bands from nearer to farther along that side, allowing partial and empty bands. This is increasing $X$ with ties within a band. At each of the $31$ boundaries declare entries of earlier bands old. In a block with $O$ old entries cut after the $(O-r)$-th old when $O>r$, before the list otherwise. These cuts are nondecreasing in the boundary index. Counting from the right, adding old entries cannot move the $(r+1)$-st old to the left.

Mark each old entry in each corresponding suffix, at most $31r$ marks. In each prefix there are at most $L/p+1$ new entries by dividing at each $p$-th old, ignoring those end old entries and including any final partial group. At least $r$ old entries follow when the prefix is nonempty.

Split at cuts and at every omitted mark. This gives at most $32+31r\le 33r$ windows per block, consecutive in the full angular order. Label the windows between cuts $j-1$ and $j$ by $j$, using the start and end for the two exterior cuts. Every entry is in band $j$ or farther away because old entries in the preceding suffix were marked. A center is eligible only in band $j$ itself. Other entries remain as witnesses. The ineligible farther centers are in the new part of the corresponding prefix. Thus losses of centers divided by $L$ are at most

\[
31r/L+31/p+31/L.
\]

For a pair $a,q$ in distinct bands with $a$ to the left, suppose each is eligible at the other. The window at $a$ is in $q$'s band or farther right. The window at $q$ is in $a$'s band or farther left. They are disjoint.

\section{Weighted count in two kinds of chain}

Continue to assume that every hole of $S$ is an upper cap in horizontal order.

Take a convex group $B$ of $a$ points in $S$. Write $P = S \cap \operatorname{conv} B$ and $d=|P|-a$. For integers $h\ge k\ge 3$ put $J=\sum 1/(j+1)$ from $j=k$ through $h$. We have

\[
\begin{aligned}
 a&\le 5h/J+10d/J+H(P)/[J(k+1)]^5 &&\text{for an upper cap},\\
 a&\le 2+h/J+2d/J &&\text{for a lower convex chain}.
\end{aligned}
\]

Call a chord unsafe if some point of $P$ is below its segment at intermediate $x$. If eligible in the sense of \S2, it must have a blocked side. Indeed take a visible point with intermediate $x$ below it by minimizing area within the original triangle. If neither side were blocked, retain that visible point in the empty quadrilateral on its side and join to the other one. This would give a hole with a positive triple in increasing $x$, impossible. Each unsafe eligible pair with index gap $j$ has weight $1/(j+1)$ at most the \S2 weight because the shorter side count is at most $j-1$. Thus their total weight is at most $2d$.

In an upper cap count the increasing choices of six vertices with gap lengths $j_{1},\ldots ,j_{5}$ in $[k,h]$. Use product weight $\prod 1/(j_{i}+1)$. There are $\max (0,a-\sum j_{i})$ possible starts for fixed gaps, so total weight is at least

\[
aJ^5-5J^4\sum_{j=k}^h j/(j+1)\ \ge\ aJ^5-5hJ^4.
\]

Every gap actually used has two or more vertices on each side of its chord by the sizes of the gaps. At a specified gap position, fixing the unsafe pair and the other four lengths determines the start. So this pair there costs at most $J^{4}/(j+1)$. Removing all unsafe choices costs at most $10dJ^{4}$. Each remaining choice is a hole since an interior blocker would be below one of those five segments at intermediate $x$. The choice is unique in sorted order and has weight at most $(k+1)^{-5}$. Rearranging proves the upper-cap bound.

For a lower convex chain, every eligible chord of gap $j\ge 3$ skips a point below it. At least $a-2-j$ such chords are eligible. If $a-j\ge 3$ all $a-j$ are eligible, and otherwise the lower bound is nonpositive. Summing gives $(a-2)J-h \le 2d$. This also handles short groups.

\section{Application without a cap test on the long windows}

At a pivot use all entries of each window as witnesses for a positive triple. Its bad centers are an upper cap in $(Y,-X)$ by Part I. Hence $X$ is strictly convex along them as a function of $Y$. Split them into a decreasing part and an increasing part in $X$, assigning the minimum only once. In increasing $X$ the decreasing part forms a lower convex chain, since reversing the order changes the triple sign. The increasing part is an upper cap. These statements hold also in original $x$ coordinates by \S7. The parts have disjoint hulls by angular separation, also across windows. Singletons and empty parts cause no loss.

For $g$ windows at the pivot let $y$ be the total number of bad entries divided by $m$. The disjoint hulls enclose at most $m-ym$ other points and contain in all at most $Cm$ holes if $H(S)\le Cm$. Thus

\[
y\le(6h/J+2)g/m+(10/J)(1-y)+C/[J(k+1)]^5.
\]

For the final sizes take any integer $t\ge 4$ and

\[
k=t-1,\qquad h=\exactpower{2^{18}}t,\qquad C=(6t)^5+1,\qquad L=\exactpower{2^{27}}rt.
\]

The harmonic sum $J\ge \log ((h+2)/(k+1))>18 \log 2>62/5$ by Part II. With $g\le 33rm/L$ we obtain

\[
\begin{aligned}
 (6h/J+2)g/m&<198\cdot5/(512\cdot62)+66/(\exactpower{2^{27}}t)<32/1000,\\
 C/[J(k+1)]^5&<7777(5/62)^5<27/1000,\\
 y&<59/1000+(25/31)(1-y),\qquad y<12/25.
\end{aligned}
\]

The use of two separate chain estimates avoids any hypothesis of triangular views for the entire long window. Its length can far exceed $W$.

\parthead{VII}{The threshold and its inverse}

We now prove Theorem~\ref{main}. The constants in the following section specify the threshold using finite arithmetic.

\section{All parameters}

Write $F(x)=2^{3x}$, with superscripts in parentheses denoting composition and iteration zero the identity. The integers $b,p,e,f,W,r,j$ are absolute and are chosen first.

\[
\begin{aligned}
 b&=2F^{(22)}(\exactpower{2^{37}}),\qquad p=\lceil\sqrt{2b}\rceil,\qquad e=\lceil b/p\rceil,\qquad f=\lceil(b+e)/p\rceil,\\
 W&= b+p+1+e+f,\qquad r=b\big(2+\lceil b/(f+2)\rceil\big),\qquad j=W-5,\\
 B&=(6t)^5,\qquad C=B+1,\qquad L=\exactpower{2^{27}}rt,\qquad R=\exactpower{2^9}L,\\
 s&=F^{(j)}(R),\qquad N_t=F^{(s-5)}(4s^2).
\end{aligned}
\]

For any real $A>0$ take $t=\max (4,\lceil A^{1/5}/6\rceil )$. This gives the requested weak lower bound $An$, in fact a strict one. For $A\le 0$ threshold one suffices for the weak bound. The integer target version needs only integer operations, including ceiling roots. The recursion is finite and no size depends on a set selected later.

\section{The contradiction when all holes are upper caps}

Suppose $S$ has $m\ge s$ points with distinct horizontal coordinates, $H(S)\le Cm$ and all its holes upper caps in horizontal order. Use both angular lists at each pivot in full blocks of size $L$ as in \S21. Discard remainders and blocks touching a point on more than $D=\exactpower{2^{20}}CL$ holes. There are at most $6Cm/D$ such points by summing incidences.

In every remaining block test all consecutive intervals of at most $W$ entries at every insertion prefix as in \S7. Discard the full block if an interval contains a hole failing the angular cap condition. Each failure has an actual light apex $c$ and at most $W-6$ obstacles, with all obstacles present at the time of the test. At $c$ take the entire family of base pairs from holes through $c$. Both the union of endpoints and the set of other vertices sharing holes with $c$ have size at most $5D$.

Apply Part II with input $R$. Its size threshold is $F^{(W-5)}(R)=s$. We have $R\ge \exactpower{2^{14}}$, $C\le R^{5}$ and $10D+2\le R^{10}$. Each exceptional apex-viewer pair determines just one block even when many cuts expose it. The total fraction of directed entries lost out of $m^{2}$ is less than

\[
2L/m+6CL/D+L/R<1/400.
\]

Every retained interval used in the test now has both cap conditions. Part V applies within it. Thus \S21 loses at most an additional fraction $31r/L+31/p+31/L < 1/2048$ to marks and ineligible centers. At every pivot \S23 bounds the bad centers by $12m/25$. The only density ceiling used for the long-window estimate was on $S$.

For $32$ balanced bands the number of unordered pairs in distinct bands is at least $(31/64)m^{2}-m/2$ by the maximum band size. Each excluded pair is covered at least once by the directed losses. Pairs passing at both ends have disjoint windows. They therefore give, by \S3, more than

\[
m^2\left(\frac{31}{64}-\frac{1}{2m}-\frac1{400}-\frac1{2048}-\frac{12}{25}\right)>m^2/1024>3Cm
\]

distinct opposite pairs. The last comparisons follow from $m\ge F(R)$, $R\ge \exactpower{2^{14}}$ and $C\le R^{5}$. This contradicts the three opposite pairs per hole.

\section{Extraction in an arbitrary n-point set}

Assume $n\ge N_{t}$ and $H(P)\le Bn$. Choose a horizontal direction avoiding coincidences. At each pivot use full angular blocks of size $s$, now with no prefix tests. Discard remainders, blocks touching points on more than $D'=\exactpower{2^{20}}Cs^{2}$ holes, and blocks in which some hole fails the angular cap condition. Again each failure has an actual light apex and at most $s-6$ obstacles. Use Part II with input $4s^{2}$. Here $C<s$ and $10D'+2\le (4s^{2})^{10}$, and the size requirement is exactly $N_{t}$.

Also discard blocks whose number of holes exceeds $C$ times their size. Their hulls at a pivot are disjoint and each is an island, so such blocks cost at most $Bn/C$ entries per pivot. The loss out of $n^{2}$ is at most

\[
2s/n+6/(\exactpower{2^{20}}s)+1/(4s)+B/C<1-1/n.
\]

Indeed $1-B/C=1/C$, $s>C$ and $n\ge 2^{12s^{2}}>16s^{2}$. Hence fewer than $n(n-1)$ entries are lost. A remaining block projects by \S3 to an $s$-point set with distinct angular coordinates, all holes upper caps and density at most $C$. This contradicts \S25 and proves the threshold for every $n \ge N_{t}$.

\section{A divergent factor with strict rounding}

Define a height function and a clamped logarithm by

\[
T(0)=1,\qquad T(i+1)=2^{T(i)},\qquad
 \lambda(n)=\min\{i\ge0:T(i)\ge n\},\qquad
 \ell(x)=\log_2(\max\{2,x\}).
\]

For positive integers $n$ put

\[
z(n)=\left\lfloor\frac{\ell^{(j)}(\lambda(n))-2}{3\cdot\exactpower{2^{36}}r}\right\rfloor .
 \qquad
 \frac{X_6(n)}n\ \begin{cases}
 >(6z(n))^5 &\text{if }z(n)\ge4,\\
 \ge 0 &\text{if }z(n)<4.
 \end{cases}
\]

To prove this put $E(x)=2^{x}$. For $x\ge 2$ and $i\ge 0$, $E^{(i)}(3x+2)\ge 3F^{(i)}(x)+2$. One more exponential gives at least $4F^{(i+1)}(x)$, sufficient for induction. As $12s^{2}+2\le 2^{s}\le T(s)$ for $s\ge 16$, the outer threshold is at most $T(2s)$. Thus

\[
n<N_t\ \Longrightarrow\ 
 \lambda(n)\le2s<E^{(j)}(3R+2)\ \Longrightarrow\
 \ell^{(j)}(\lambda(n))<3\cdot\exactpower{2^{36}}rt+2.
\]

Each right-hand comparison value before taking a logarithm is greater than two. Clamping the left input to two if needed preserves a strict inequality. If $z(n)\ge 4$ use $t=z(n)$. The final strict inequality contradicts the definition of the floor, including when the quotient is exactly integral. The nonnegative branch covers $n=1$, for which $\lambda (1)=0$. As $\lambda$ tends to infinity and $j$ is a fixed finite integer, the clamped iterate tends to infinity too. This proves divergence without an asymptotic inversion.

\roles
\end{document}